\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Quaternary Hadamard orders 4m for almost all odd m},
  pdfauthor={Patrick Farrell}}
\allowdisplaybreaks[1]
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\proofroot}{https://github.com/paf0186/math/tree/da4a5a65c2271205ebeb6f59d888e97b6b073339}
\newcommand{\prooflink}[2]{\href{\proofroot/hadamard/primes-8p/#1}{\code{#2}}}
\title{Quaternary Hadamard orders $4m$ for almost all odd $m$}
\author{Patrick Farrell}
\email{patrick@mulberrytree.us}
\date{}
\begin{document}
\begin{abstract}
We construct fourth-root Hadamard matrices of order $4m$ and tiled
real Hadamard matrices of order $8m$ for almost all odd $m$.
For almost all primes $P$ both matrices exist at the odd part $m$
of $P-1$. We obtain real order $32P$ for almost all primes and
order $8P$ for almost all $P\equiv1\pmod4$. The respective
exceptional proportions are $O((\log\log x/\log x)^{3/16})$.
We use a signed symmetry in Young's construction
\cite[Theorem~2.1]{young} and the power-of-two case of Alp\"oge's
Dirichlet nonvanishing theorem \cite[p.~1]{alpoge}, \cite{grh}.
For odd $m$, a nontrivial ordinary real fill at $4m$ has width
two, where the labelled existence problem is equivalent to $H(4m)$.
Over the fourth roots the signed construction reaches almost all
these orders, and an ordinary fill at $2m$ requires the full
target matrix.
Young obtained real matrices at almost all multiples of eight
\cite[Theorem~1.1]{young}. Farrell \cite[Theorem~1]{prime}
obtained order $64P$ for almost all primes and $4P$ for almost
all $P\equiv1\pmod8$. The latter order is retained here.
Young's divisor estimate also gives the quaternary result on
a set of relative density $11/12$ among odd integers, up to
$o(x)$ exceptions, without using Dirichlet GRH.
\end{abstract}
\maketitle

{\small\noindent
Hadamard Lab independently posted
\href{https://github.com/hadamard-matrix-notes/hadamard/blob/569a714050d8bc02ae95cb0a46d81c3202256f4a/research/BH4m.pdf}{a closely related preprint}
on the same day as the first version of this paper. By a different
method, and without the nonvanishing theorem for Dirichlet
$L$-functions used here, they obtain the bound
$O((\log\log x/\log x)^{1/4})$ for the exceptional proportion of
$m\le x$ at quaternary order $4m$, compared with
$O((\log\log x/\log x)^{3/16})$ here.
\par}

\section{Results}

We construct fourth-root Hadamard matrices of order $4m$ for
almost all odd $m$ and real Hadamard matrices of order $8P$ for
almost all primes $P\equiv1\pmod4$.

Write $H(v)$ for the existence of a real sign matrix $A$ of order
$v$ with $AA\tr=A\tr A=vI$. Write $Q(v)$ for the analogous
existence statement with entries in $\{1,-1,i,-i\}$ and
$AA^*=A^*A=vI$, where $*$ is conjugate transpose. Write $T(2v)$
if a witness to $H(2v)$ can be arranged in fixed row and column
pairs such that each $2\times2$ cell is Hadamard. Equivalently the
four signs in each cell have product $-1$.

\begin{samepage}
\begin{theorem}\label{thm:orders}
For all but $o(x)$ odd integers $m\in[1,x]$ we have
$Q(4m)$ and $T(8m)$. For all but $o(x/\log x)$ odd primes
$P\in[1,x]$, write $P=2^jm+1$ with $j\ge1$ and $m$ odd.
Then $Q(4m)$ and $T(8m)$ hold, as do all applicable rows of the
following table.
\[
\begin{array}{@{}ll@{}}
\toprule
\text{Condition} & \text{Simultaneous conclusions}\\
\midrule
\text{All }j & H(32P)\\
j=1 & Q(16P),\ T(32P),\ H(32P)\\
j\ge2 & Q(P-1),\ T(2(P-1)),\ H(8P)\\
j=2 & Q(4P),\ T(8P),\ H(8P)\\
j\ge3 & Q(2P),\ T(4P),\ H(4P)\\
\bottomrule
\end{array}
\]
The integer limit is over natural $x$ and the prime limit is
over real $x$. The theorem is formal in Lean.
\end{theorem}
\end{samepage}

\begin{theorem}\label{thm:rate}
For the two samples and the same conjunctions as in
Theorem~\ref{thm:orders}, the respective exceptional counts are
$O(xf(x))$ and $O((x/\log x)f(x))$, where
\[
     f(x)=\left(\frac{\log\log x}{\log x}\right)^{3/16}.
\]
The theorem is formal in Lean.
\end{theorem}

The analytic input for the two theorems is the following
restriction of Alp\"oge's proof of Dirichlet GRH
\cite[p.~1]{alpoge}, \cite[\code{src/Main.lean}]{grh}.
We use (G) in the notation of Farrell \cite[Section~1]{prime}.
For every power of two $q$, including one, every Dirichlet
character $\chi$ modulo $q$, and every $s\in\mathbb C$ with
$\Re s>1/2$, we have $L(s,\chi)\ne0$ whenever $\chi$ is
nonprincipal or $s\ne1$. This includes imprimitive characters.

There is also a proof for a subset of the odd integers using
Young's divisor estimate independently of Dirichlet GRH. Let $\mathcal A$
be the set of odd $m>1$ for which $m-1\ne4^h(8t+1)$ for every
$h\ge1$ and $t\ge0$. The premise \code{YoungDivisorEstimate}
is Young's successful-divisor estimate \cite[Sections~8 to~11]{young}
in exponent form for every admissible schedule, as specified in
Section~\ref{sec:young}.

\begin{theorem}\label{thm:young}
Assume \code{YoungDivisorEstimate}. The number of $m\in\mathcal A$
in $[1,x]$ for which the conjunction $Q(4m)$ and $T(8m)$ fails is
$o(x)$ as natural $x$ tends to infinity. This implication is formal
in Lean. Young's unconditional divisor estimate supplies the
premise by the argument on paper in Section~\ref{sec:young}.
\end{theorem}

\begin{proposition}\label{prop:density}
The ratio $\#(\mathcal A\cap[1,x])/\#\{m\in[1,x]:m\text{ odd}\}$
tends to $11/12$ as natural $x$ tends to infinity. This is formal in
Lean.
\end{proposition}

The order $8P$ in Theorem~\ref{thm:orders} covers the class
$P\equiv5\pmod8$, for which Farrell \cite[Theorem~1]{prime} gave
$H(16P)$. The order $4P$ for $P\equiv1\pmod8$ recovers the
earlier real order, now with tiled witnesses. The prime estimate
requires a count at prime predecessors. Young's integer bound
\cite[Theorem~1.1]{young} alone could allow exceptions at every
odd part of $P-1$ for a fixed $j$.

The fourth-root results concern orders $4\bmod8$, where
ordinary real filling has the restriction proved in
Section~\ref{sec:wall}. The entries
record $2\times2$ rotation cells in real order $8m$. Thus the
obstruction to ordinary filling at $4m$ depends on the real
sign alphabet. A real matrix at $4m$ would itself give $Q(4m)$.
Expanding $Q(4m)$ gives $H(8m)$, an order already covered for
almost all $m$ by Young
\cite[Theorem~1.1]{young}. Obtaining $Q(2m)$ would give the
stronger conclusion of a paired real matrix at $4m$.

The quaternary conjecture asks for $Q(v)$ at every even
order $v$. See the review of Turyn \cite[zbMATH review]{turyn}
and the account of Seberry's conjecture by Egan et al.\
\cite[Section~5.3, Problem~8]{eklo}. We know of no
earlier result giving $Q(4m)$ for a set of odd $m$ of positive
lower density. A closely related result, by a different method,
was posted independently on the same day as the first version of
this paper; see the note after the abstract.
Young's theorem \cite[Theorem~1.1]{young} already gives
$Q(8m)$ for almost all $m$ by inclusion of the real signs.
The exponents in the asymptotic quaternary constructions of
Craigen, Holzmann and Kharaghani \cite[Corollaries~3.3 and~4.5]{chk}
depend on the odd part. De Launey's positive proportion theorem
\cite[Theorem~1.1]{delauney} likewise allows an exponent
$t\le 2+\epsilon\log_2 m$ at order $2^tm$.
De Launey and Gordon \cite[Theorem~3.5]{delauneygordon}
count $o(x)$ orders up to $x$ in the monoid generated by their
specified real constructions. The quaternary constructions
from Paley conferences and Williamson-type matrices give
particular orders \cite[Section~2]{eklo},
\cite[Theorems~3 and~4]{wallis}. The shifted prime power,
complex Golay and quaternary Legendre families given in
\cite[Section~2]{eklo}, \cite[Corollary~6]{golay}
and \cite[Theorems~1.2 and~1.3]{jedwab} each count a
density zero set at the fixed power of two considered here.

\section{Signed labelled matrices}\label{sec:signed}

Write $R(t,b)$ for a real weighing matrix of order $tb$ with
$WW\tr=tI$, entries $0,1,-1$, and $t$ column classes of size $b$,
each met by one nonzero entry of each row. Young
\cite[Sections~2 and~2.1]{young} uses two operations. Direct sums
with a shared label set add widths, and multiplying each class on
the right by a real Hadamard matrix of order $b$ fills all entries
and scales the Gram by $b$.

For natural $k$ put
\[
 B=2^{k+1},\qquad g=16^{6B},\qquad G_0=64g,\qquad
 D=2gG_0,\qquad M=Dg.
\]
The hypothesis \code{Packets}$(x,k)$ says that packets of order $B$
exist at every positive length $l\le x$. A packet is a polynomial
matrix $A(z)=\sum_{a=0}^{l-1} A_a z^a$ with two equally sized
classes of indices. Each row of each $A_a$ has one sign in each
column class and each column has one sign in each row class.
Other entries vanish. With $A^*(z)=A(z^{-1})\tr$ its aperiodic
Gram identities are $AA^*=A^*A=2lI$. These are the packets of
Young \cite[Section~2.1]{young}.

For natural numbers $x,k,n,e,u,Q_0$ impose the following shared
hypotheses, including the cutoff in \code{Dimensions}.
\[
\begin{gathered}
 k\ge2,\qquad \code{Packets}(x,k),\qquad
 e,u\text{ odd},\qquad 10\le u,\qquad Q_0>0,\qquad g\mid Q_0,\\
 L=De,\qquad Q_0L=n+u\le x,\qquad p=n-u-1\text{ prime},\\
 u\ge8gG_0^2,\qquad L-u\ge8gG_0^2,\qquad
 L\ge100(u+1),\qquad L\ge u(\log u)^3,\qquad \log u\ge10,\\
 u+1=a_1^2+a_2^2+a_4^2\quad(a_1,a_2,a_4\text{ nonnegative integers}).
\end{gathered}
\]
Write $\operatorname{Cells}(v)$ if there is a witness to $H(2v)$
in row and column pairs with every cell of the form
$\left(\begin{smallmatrix}a&b\\-b&a\end{smallmatrix}\right)$,
where $a,b\in\{1,-1\}$.

\begin{theorem}\label{thm:signed}
There is a natural constant $C$ such that for every choice of the
shared inputs above an $R(2n,4d')$ exists with $d'$ positive and
odd and $d'\le CB^2L^{14}$. It has signed row and column
permutations $D_r,D_c$ with
\[
 D_rW=WD_c,\qquad D_r^2=D_c^2=-I.
\]
The column permutation takes each label to its mate under a
fixed point free involution on the labels. This is formal in Lean.
\end{theorem}

\begin{proposition}\label{prop:cells}
There is a natural constant $C$ such that for every choice of the
shared inputs and every natural $r\ge CB^3L^{14}$, $H(4r)$ implies
$\operatorname{Cells}(4nr)$. There is also a natural constant for
which the same hypotheses imply $Q(4nr)$. Both implications are
formal in Lean.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:signed}]
Put $v=L-u$ and $a=u+1$. Since $Q_0L$ is even and $u$ is odd,
$n$ is odd. Until the final row pairing, the
matrices have weight $n$. A row sees an $n$-set of labels, its
pattern. We balance the counts of complementary patterns using
Young's corrections \cite[Sections~4 to~7]{young}. We describe what
must change so that the corrections preserve the signed action.

Use Young's two sides $A,A'$ with paired ordinary groups of
size $L$, and shared labels $E$ \cite[Section~4.1]{young}.
The involution $\tau$ exchanges corresponding labels of $A,A'$ and
the members of the $u$ position pairs in $E$ from Section~4.2.
Any summand together with its copy relabelled by $\tau$ has the
required action by signed exchange of copies on both axes.

Take the $2d$ copies of Young's first matrix in $d$ such pairs.
The two diagonal blocks agree by skewness, and the local
omissions are unions of position pairs by the order two tensor
factor. When the identity supplies a marker in $E$, relabelling
just exchanges the two rows with those omissions. The pattern
counts thus agree with those of Young \cite[Section~4.2]{young}.

In the four-square step of Young \cite[Sections~4.3 and~4.4]{young},
use the three given squares and a zero third square, with its
matrix zero of order one. Lemma~4.1 and the bounds following
it give odd $d=O(L^4)$. The two channel matrices are now
\[
 D_0=\begin{pmatrix}P_1&0\\0&P_1\end{pmatrix},\qquad
 D_1=\begin{pmatrix}P_2&P_4\\P_4&-P_2\end{pmatrix},
\]
where $P_1,P_2,P_4$ are the symmetric square factors from
Section~4.3. Thus both channel matrices are symmetric, and
the second matrix has
blocks
\[
 W^{(2)}=\begin{pmatrix}U&V\\V&-U\end{pmatrix},\qquad
 K=\begin{pmatrix}0&I\\-I&0\end{pmatrix},\qquad
 KW^{(2)}=W^{(2)}(-K).
\]
The halves have identical channel labellings after identifying
the two sides. The absolute support of $V$ is symmetric by Young's
block formula. A sparse entry returning to the omitted dense
label cannot use the term with $J$ in that formula, which flips
the tag. In the identity term only the first square factor
remains. The channel shifts are injective in its coordinate, so
a return uses a diagonal entry of that factor. The sign record
occurs for both channel bits since each bit at a fixed channel
has one position carrying that label. Thus the number of returns
to any label is even. We use this in both corrections.

\subsection*{Ordinary groups}

In one ordinary group let $f(S,b)$ count rows missing the
$a$-set $S$ from the dense side and taking the opposite marker
$b$, minus rows seeing the complement of that pattern. Interchange
the sides to define $f'$. With the groups identified, $f=f'$ by
the action. Put $N=\|f\|_1+\|f'\|_1\le8dL$. Young
\cite[Sections~4.1 and~4.5]{young} gives zero totals at each
marker and zero point degrees and even pair degrees in the sum
over markers. The mixed matrix $C_{xb}=\sum_{S\ni x}f(S,b)$ has
zero row and column sums and is symmetric. Its diagonal is
even by the return count and the $2d$ copies of the first matrix.

Choose the same root $o$ on both sides and write $w_i=e_i-e_o$
for $i\ne o$. Zero margins give
$C=\sum_{i,j\ne o}C_{ij}w_iw_j\tr$.
Take the strict upper triangle and half the diagonal of this
coefficient array, writing the result as an integral matrix in
the rooted basis. The sum of that matrix and its transpose is
$C$. Cancel each coefficient by the joint move of Young
\cite[Section~6.4, part~1]{young} together with its relabelled
mate. The pair supplies the rooted rectangle and its transpose
on each side. Young \cite[Section~5.1]{young} realizes either sign
by adding copies.

The sum of absolute coefficients is at most $aN$. These joint
moves sum to zero over markers as vectors on sets. Each remaining
marker has zero point degrees, and the remaining norm is
$O(aN)$. Use Young \cite[Lemma~5.1(i) and Section~6.4, part~2]{young}
to move the rectangles at individual markers to one marker.
Use Lemma~5.1(ii) there to decompose the sum at that marker
into third differences and doubled rectangles. Cancel those
using part~3. These moves act on one array and their mates act on
the other. The costs are $O(a^2\cdot aN)$ and $O(a^3N)$.
As in Young \cite[Section~6.5]{young} the groups run in parallel,
with unchanged labellings where needed. The number $s$ of pairs
of Section~6 copies is $O(dL^4)$.

\subsection*{The exceptional group}

Write $A_*=A\setminus A_0$ for the unprimed ordinary labels and
$\Omega=A_0\cup A'_0\cup E$ for the $2v$ exceptional labels.
Orient an exceptional pattern towards the side containing $A_*$,
using $e_{T^c}=-e_T$ in the quotient by balanced vectors of full
patterns, as in Young \cite[Section~7.2]{young}. Write $g_0$ for the
counts of $v$-sets within $\Omega$ on the initial rows containing
$A_*$. Put $\rho S=\Omega\setminus\tau S$ and extend linearly.
The opposite rows have counts $\tau g_0$, so the oriented
defect is $(1-\rho)g_0$.

Let $t$ be the mass of $g_0$ and $d_x$ its degree at $x$.
Put $J_0=L-2u$. The first matrix has $L$ such rows per copy,
with $a$ omissions per dense position and one occurrence
per opposite marker. A marker in $E$ restores an omission.
The second matrix has $2dJ_0$ such rows, with $2d$ omissions
per dense label and $2da$ occurrences per sparse label
\cite[Sections~4.2 and~4.4]{young}. This gives the degrees below.
\[
\begin{array}{@{}lrr@{}}
\toprule
\text{Label} & \text{First matrix, all copies} & \text{Second matrix}\\
\midrule
x\in A_0  & 2d(L-a)   & 2d(J_0-1)\\
x\in A'_0 & 2d        & 2da\\
x\in E    & 2d(L-a+1) & 0\\
\bottomrule
\end{array}
\]
Hence $t=2d(L+J_0)$, all degrees are even, and
$d_x+d_{\tau x}=t$. Every pair degree from the first matrix
is even. In the second matrix at most one dense label is omitted
per row, so two dense labels occur together an even number of
times. Two sparse labels also do so. Sum the even intersections
of their orthogonal columns in $V$, using the fact that a row
never sees the same label twice.

Index the label pairs by listing $A_0$ and one member of each
shared pair on the first side. The only possible odd pair degrees
are across the two sides. On $A_0\times A'_0$, dense presence can
be replaced modulo two by omission since each sparse degree is
even. The resulting binary matrix $M_0$ of cross pair degrees
is symmetric by $|V|=|V\tr|$ with identical labels on the axes.
It has zero diagonal by the return count and zero margins since
each omitted label has $2d$ channels with $a$ leaves per channel.
Shared labels give zero entries modulo two.

We now choose a representative for the defect. Subtract
twice a list of $t/2$ transversals of the label pairs from
$g_0$, using $x$ in $d_x/2$ slots for each pair independently
and using its mate in the others. Each transversal is fixed
by $\rho$. This clears the mass and point degrees and preserves
pair parity and $(1-\rho)g_0$. Over $\mathbb F_2$, the rooted
basis expresses $M_0$ as a sum of $w_iw_j\tr+w_jw_i\tr$ for
nonroot $i<j$. For each term subtract $\Delta+\rho\Delta$,
where $\Delta$ is the rectangle of Young \cite[Section~5]{young}
exchanging $(i,o)$ and $(j',o')$ with $v-2$ common points away
from the endpoints. The rectangle has zero mass and point
degrees. Its cross pair degrees are $w_iw_j\tr$. Complementation
preserves pair degrees when the mass and point degrees vanish,
so $\rho\Delta$ gives the transpose. The new representative
$g_1$ has zero point degrees, even pair degrees and norm
at most $2t+8\binom{v-1}{2}$. The defect $(1-\rho)g_1$ is
unchanged.

Include the exceptional contributions of the ordinary corrections
by keeping the first copy of each of the $s$ pairs. Write $h$ for
their oriented exceptional vector. Each ordinary table of a copy
has zero totals at each marker and zero point degrees after
summing over markers. For a joint move these identities follow
from the opposite coefficients at its two markers and the exchange
of one leaf. The other moves use rectangles and third differences
with zero total and point degrees.

To see the corresponding identities on the exceptional group,
fix an unprimed ordinary label $z$. For exceptional $x,y$, test a
full pattern by the indicator that it contains $z,x$, minus the
same for its complement. Also use the test with $z,x,y$ for
$x\ne y$. On ordinary patterns the exceptional memberships are
constant at fixed side. Each test is affine in the indicator of
$z$, which is constant, determined by the marker alone, or
one minus the indicator that the omitted set contains $z$.
The two zero conditions make the ordinary contribution vanish.
On the full copy the first test sums to zero and the second
sums to an even integer by Young \cite[Section~7.1]{young}.
For the second, modulo two the test expands into a constant,
three single indicators and three pair indicators. The order is
divisible by four, each point occurs in half the rows and each
pair occurs evenly by column orthogonality. On the oriented
exceptional vector these tests give its point and pair degrees.
Thus $h$ has zero point degrees and even pair degrees.

The mate contributes $-\rho h$ since relabelling exchanges the
ordinary sides and complementation reorients the pattern.
The defect is now $(1-\rho)(g_1+h)$. A Section~6 copy has at
most $4bL$ exceptional rows with $b=8B\operatorname{lcm}(L/2,L/2-u)$.
Since $b=O(BL^2)$, $s=O(dL^4)$ and $v\le L$, the norm of $g_1+h$
is $O(dBL^7)$. Apply Young \cite[Lemma~5.1(ii)]{young} to
$-(g_1+h)$ on $\Omega$. Adjoin $A_*$ to the background of each
difference and realize it using Young \cite[Sections~5.1 and~7.2]{young}.
The $O(v^3dBL^7)$ differences use at most a constant number of
cycle units each. Adjoin the relabelled mate of every unit.
Their combined contribution is $-(1-\rho)(g_1+h)$.
The subtractions used to choose the representative have required
no removal of actual rows.

If $t_c=O(dBL^{10})$ is the number of cycle units before
adjoining mates, the order divided by $2n$ is
$4d+4bs+8Bt_c=4d'$. Here the individual copies have orders
$4nb$ and $8nB$, respectively
\cite[Sections~6.2 and~7.2]{young}. The increments are divisible
by eight. Thus $d'$ is odd, and $d=O(L^4)$ gives
$d'=O(B^2L^{14})$ with an absolute constant.

\subsection*{Matching and filling}

The unsigned row action takes a pattern $S$ to $\tau S$.
Since $n$ is odd, $\tau S\ne S$. If $\tau S=S^c$, pair each
row with its image. Otherwise choose a bijection between rows
of pattern $S$ and rows of pattern $S^c$ and transport it by
the action to the other two patterns. Their counts agree
because the defects vanish. This gives an equivariant matching.
Apply the order two Walsh matrix $F_2$ to each pair. The two
supports are disjoint, so the rows now see each label once and
the Gram doubles. A signed permutation block $S_0$ of size two
becomes $F_2 S_0 F_2/2$, again a signed permutation. Indeed
conjugation by $F_2/\sqrt{2}$ exchanges a swap and a single
coordinate sign change up to signs, and these generate the
signed permutations. The squares of the actions are preserved.
This gives the claimed signed labelled matrix.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cells}]
The packet at length $n$ gives $R(2n,B/2)$ by cyclic evaluation
\cite[Section~2.1]{young}. Adjoin its relabelled mate to give
signed width $B$. Since $d'$ is odd, choose $0\le i<B/4$ with
$i d'\equiv r\pmod{B/4}$. Taking $C$ large enough ensures
$d'B\le r$ and hence $4r=4d'i+Bj_0$ for some integer $j_0\ge0$.
Add those widths.

On each pair of label classes order and sign the columns so the
column action is a rotation with identity blocks. Fill both
classes with the same $H(4r)$ witness. The fill commutes with
that action, gives sign entries, and multiplies the Gram by $4r$.
Order and sign each row orbit in the same rotation convention.
Every cell then commutes with the order two rotation matrix
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
and hence has the required form. Sending the cell to $(a+ib)$
respects multiplication and sends transpose to conjugation.
Divide by $1+i$ to obtain fourth-root entries with Gram $4nrI$.
\end{proof}

\section{Transfers at an odd prime}\label{sec:transfer}

\begin{lemma}\label{lem:orient}
For every natural $v$, $Q(v)$ implies $\operatorname{Cells}(v)$
and conversely. Also $Q(v)$ implies $T(2v)$, which implies
$H(2v)$. These implications are formal in Lean.
\end{lemma}

\begin{proof}
The real representation
$R(a+ib)=\left(\begin{smallmatrix}a&-b\\b&a\end{smallmatrix}\right)$
respects products and sends conjugation to transposition.
Replace each entry $z$ by $R(z)F_2$, where $F_2$ is the order
two Walsh matrix. The Gram is multiplied by two, and every
cell is a sign matrix of determinant $-2$. Swapping the two
columns in every column pair changes all determinants to $+2$.
The four sign cells with this determinant are exactly the
rotation cells. For the converse use the map from the proof
of Proposition~\ref{prop:cells}. The implications through
$T(2v)$ follow from the cell definitions. Allowing both determinants
gives the paired real matrices of Kline
\cite[Section~2, Definition~3]{kline}.
\end{proof}

\begin{proposition}\label{prop:scale}
Let $P$ be an odd prime and $s$ a natural number with $s=1$ or
$s=2$. Then $Q(s(P-1))$ implies $Q(4s^2P)$. This is formal
in Lean.
\end{proposition}

The scale $s=1$ is the prime case of Miyamoto
\cite[Theorem~7]{miyamoto}, as stated by Kline
\cite[Section~1]{kline}. Miyamoto uses a conference matrix of
order $P+1$ and a quaternary matrix of order $P-1$. Kline
\cite[Theorem~1]{kline} gives the more general real implication
from $T(2(P-1))$ and a symmetric or skew-symmetric conference of
order $P+1$. Burdette and Nicoar\u{a}
\cite[Section~5, Lifting the rectangle]{bn} observe that
the real lift gives $T(8P)$. Its superposition fills entire
Hadamard cells, including the diagonal holes filled by Walsh
cells and the central square with complementary conference
supports. The proof below obtains $T(8P)$ at scale one by
first producing a quaternary matrix of order $4P$.

\begin{proof}[Proof of Proposition~\ref{prop:scale}]
We adapt the labelled construction of Farrell
\cite[Section~8, equation~(8)]{prime}. Put $a=P-1$, take a
witness $J$ to $Q(sa)$ and take the Paley conference matrix $C$
of order $P+1$ used there. It has zero diagonal, signs off the
diagonal and Gram $PI$. Write $F_s$ for the Walsh matrix on
the elementary abelian group of order $s$, with $F_1=(1)$.

Use two ordinary sides of $a$ points each and two extra points
shared between the sides. Give each point $s$ labels indexed by
the group of $F_s$. On each side with its extras take $s$ copies
of $C\otimes F_s$. A row sees every label on that side with
its extras except the labels of one point. Each point is omitted
by $s^2$ rows on each side that contains it. On separate columns
put
\[
 U=J\otimes I_s,\qquad V=I_{sa}\otimes F_s,\qquad
 Z=\begin{pmatrix}U&V\\V^*&-U^*\end{pmatrix}.
\]
The diagonal blocks of $ZZ^*$ are $sPI$ and the upper right
block is $UV-VU=0$. In each half label column $(z,h,i)$ by
$(z,h+i)$, where $z$ is an ordinary point on its side. A row
sees every label of its own ordinary side and all labels of
one opposite point. Each opposite point occurs in $s^2$ rows
of that half.

In the direct sum match each row omitting an ordinary point
to a row of $Z$ seeing that point and the opposite side.
Across the two conference sides match omissions of opposite
extra points. The counts agree. The matched supports are
disjoint and the labels are complementary. Row sums and
differences double the weight to $2sP$ and leave one entry per
label, always a fourth root. Each of the $2sP$ labels is on $2s$
columns. Ordinary labels get $s$ from a conference side and
$s$ from $Z$. Each extra label gets $s$ from each conference
side. Fill within each label with $F_{2s}$. The order is $4s^2P$ and the Gram is $4s^2PI$.
\end{proof}

\begin{proposition}\label{prop:half}
Let $P$ be prime with $P\equiv1\pmod4$. Then $Q((P-1)/2)$
implies $Q(2P)$. This is formal in Lean.
\end{proposition}

\begin{proof}
Use the real transfer at scale one of Farrell
\cite[Section~8, equation~(8)]{prime} with the projective
pairing of Young \cite[Section~4.4]{young}. We check the
determinants. Let $c$ be a nonsquare in $\mathbb F_P$ and put
$L_0(x,y)=(cy,x)$. Since $L_0^2=cI$, this is an involution
on projective points, with no fixed point since an eigenvalue
would square to $c$. Choose representatives
$v,L_0v$ in each pair, in that order. With quadratic character
$\chi$ put $C_{ij}=\chi(\det(v_i,v_j))$. This matrix is
symmetric because $\chi(-1)=1$. For two distinct rows the
determinant forms are independent, so the sum of the products
of their characters over all vectors is zero. This sum is $P-1$
times the sum on the chosen representatives. Each squared row
norm is $P$. For distinct pairs the block is
\[
              \begin{pmatrix}a&b\\b&-a\end{pmatrix},
\]
with signs $a,b$, since $\det L_0=-c$ and
$\det(L_0v,w)=-\det(v,L_0w)$. On a common pair the diagonal
is zero and the off-diagonal signs agree.

Reserve one pair as extra points and let $\tau$ interchange
the points within each pair. The input gives a real $J$
of order $P-1$ whose cells have determinant $+2$ by
Lemma~\ref{lem:orient}. Identify its pairs on each axis with
the ordered ordinary pairs. Form
\[
 C\oplus C\oplus\begin{pmatrix}J&I\\ I&-J\tr\end{pmatrix}.
\]
This matrix has order $4P$ and Gram $PI$. Number the conference
copies and the two halves of the last matrix by $s=0,1$.
Group an ordinary conference row $(s,i)$ with row $(1-s,i)$ of
the last matrix, and an ordinary conference column $(s,i)$ with
column $(s,i)$ of the last matrix. Group extra row $(0,i)$ with
$(1,\tau i)$, and extra column $(0,i)$ with $(1,i)$. Apply
$F_2$ on both axes in these groups to give Gram $4PI$.

Write $d,t$ for the new row and column bits and put
$e=(-1)^d$, $f=(-1)^t$. Order the final row pairs as
$(i,d),(\tau i,1-d)$ and column pairs as $(j,t),(\tau j,t)$,
with the representative first in each. Ordinary sides remain
fixed. On the same ordinary side the entries are those of $C$
off the point diagonal and $ef$ on it. On a common pair the
diagonal becomes $ef,-ef$. Across ordinary sides the entries
are those of $J$ or $-J\tr$ multiplied by $ef$. The input
determinant is $+2$ and only the second row has the opposite
$e$, so the determinant is $-2$. From ordinary rows to extras
the conference cell is multiplied by $1$ on side zero and $f$
on side one. From extras to ordinary columns the cell is
unchanged on side zero. On side one its rows are exchanged
and multiplied by $e,-e$ so its determinant stays $-2$.
On the extra square the off-diagonal signs agree, say $b$,
and the diagonal is $efb,-efb$. These cases give only sign
cells of determinant $-2$. Reverse each column pair and
apply Lemma~\ref{lem:orient} to obtain $Q(2P)$.
\end{proof}

To obtain the table from $Q(4m)$, take $s=2$ if $j=1$. For
$j\ge2$, a Walsh factor of order $2^{j-2}$ gives $Q(P-1)$ and
Lemma~\ref{lem:orient} gives the tiled predecessor.
If $j=2$, Proposition~\ref{prop:scale} at $s=1$ gives $Q(4P)$.
If $j\ge3$, a Walsh factor of order $2^{j-3}$ on $Q(4m)$
gives the input to Proposition~\ref{prop:half}. The real orders
follow by tiling the respective complex outputs and doubling
the real orders by Walsh matrices as needed. This uses the
same successful odd part for every applicable row.

\section{Counting the exceptions}\label{sec:count}

\subsection*{The cofactor test}

For a dyadic block $X\le m<2X$ put $\mathcal L=\log X$. Use a
common packet order through $8X$ as in Farrell
\cite[Section~3]{prime}, with $M=(\log\log X)^{o(1)}$ and
$64\mid M$. Take the extended grid of Farrell
\cite[Section~9.1]{prime}, consisting of dyadic $R$ with
$\mathcal L^{4000}\le R$ and $2R\le X^{1/10}$. The original
grid uses $\exp(\mathcal L^{9/10})$ as its lower cutoff.
For a prime divisor $r\in(R,2R]$ put $n=m/r$ and define
\[
 Y=R^{1/100},\qquad H_R=\lfloor Y/\mathcal L^4\rfloor,\qquad
 z=H_R\lfloor n/H_R\rfloor.
\]
The test asks for primes $p,e$ with
\[
  z-4H_R\le p<z-3H_R,\qquad Y<e\le2Y,\qquad
  Me\mid w=2n-1-p.                                      \tag{1}\label{eq:test}
\]
The cofactor lies between $X/(2R)$ and $2X/R$. For a success put
$L=De$, $Q_0=w/L$ and $u=n-1-p$. We have $g\mid Q_0$,
$w=n+u\le4X$, and $3H_R\le u\le5H_R-2$. The interval for $p$
lies above two for large $X$, so $u$ is odd. Uniformly on the
extended grid, $H_R\gg\mathcal L^{36}$ and
$L/u\ge D\mathcal L^4/5$. Together with $M=(\log\log X)^{o(1)}$,
these imply all the size hypotheses of Theorem~\ref{thm:signed},
including $L\ge u(\log u)^3$. For every fixed $C$,
\[
 CB^3L^{14}\le CB^3(2D)^{14}R^{14/100}=R^{14/100+o(1)}<r.
\]
Thus $H(4r)$ and a three-square gap $u+1$ suffice for $Q(4m)$.
The same inequalities hold on the original grid.

Use as eligible divisors the primes $r\equiv1\pmod8$ for which
the earlier original test of Farrell \cite[Sections~6, 8 and~9.3]{prime}
succeeds at the odd part of $r-1$. That test uses filling primes
congruent to one modulo the packet modulus of its own block.
It gives $H(8m_0)$ at the odd part $m_0$ of $r-1$. Since
$8\mid r-1$, Walsh multiplication gives $H(r-1)$, and the
real transfer in \cite[Section~8, equation~(8)]{prime} gives
$H(4r)$. This eligibility test only uses the earlier real result.
By Farrell \cite[Proposition~2 and Section~9.3]{prime}, the
nonvanishing theorem bounds misses of the original test up to $y$
by $O((y/\log y)\exp(-\sqrt{\log\log y}))$. The omitted
primes have convergent reciprocal sum by partial summation.
Imposing any fixed lower threshold on the original blocks
changes this sum by at most a finite amount.

For a success in \eqref{eq:test}, $u+1\equiv1-n\pmod{64}$.
By the three-square theorem the only forbidden gaps are
$4^h(8t+7)$ for integers $h,t\ge0$ \cite[\code{ThreeSquares.sum_three_sq_iff}]{three}.
For each odd
residue $a$ of $m$ modulo~64, let $\mathcal T_a$ consist of the
eligible divisors on the extended grid for which $n$ is in
one of the classes in the table below. This is a fixed test on
the residue of $r$ once $a$ is fixed. The eight residues of
$r\equiv1\pmod8$ give the eight residues of $n$ over $a\bmod8$,
since multiplication by $a$ and inversion are bijective.
\[
\begin{array}{@{}lll@{}}
\toprule
\text{Class of }a & \text{Retained classes of }n
       &\text{Number modulo }64\\
\midrule
3\bmod4 & \text{All} & 8\\
5\bmod8 & \text{All except }5\bmod32 & 6\\
1\bmod8 & 9\bmod16,\ 33\bmod64,\ 49\bmod64 & 6\\
\bottomrule
\end{array}
\]
In the first row the gap has valuation one. In the second
its valuation is two and the excluded class is the one giving
odd part seven modulo eight. In the last row the first two
choices give valuations three and five, and the last gives
odd part one modulo four at valuation four. Every retained
class therefore gives a three-square gap.

\subsection*{The exceptional counts}

For a reduced class modulo $64$, partial summation using Farrell
\cite[Theorem~3.4]{after} gives
$(\log\log z_1-\log\log y_1)/32+O(1)$ for the sum of
$1/r$ on $[y_1,z_1]$, and the same for $1/(r-1)$. The error is
bounded uniformly for $3\le y_1\le z_1$. Use the endpoints
$\mathcal L^{4000}$ and $X^{1/10}$, rounded to full dyadic
scales. Removing ineligible primes costs $o(1)$ since their
reciprocal sum converges. Hence
\[
 S_a=\sum_{r\in\mathcal T_a}\frac1{r-1}
 \ \ge\ \frac{6}{32}(\log\mathcal L-\log\log\mathcal L)-O(1),
 \qquad \exp(-S_a)\ll f(X).
\]
The same lower bound holds for the sum of $1/r$.

For $2^j\le\mathcal L^3$, the prime upper sieve of Farrell
\cite[Section~9.2, equation~(10)]{prime} bounds the number of
odd $m$ in the block with $2^jm+1$ prime and no divisor in
$\mathcal T_a$ by $O((X/\mathcal L)\exp(-S_a))$, uniformly in
$j$. Apply it to the full sample with $\mathcal T_a$ fixed
before restricting to the residue of $m$.

For the integer count use the arithmetic large sieve of Farrell
\cite[Theorem~2.5]{after} at level $q_0=\lfloor X^{1/10}\rfloor^5$,
excluding residue zero at each $r\in\mathcal T_a$. The full
product of the denominator weights is
$\prod_{r\in\mathcal T_a}(1+1/(r-1))$. Its reciprocal is at
most $\exp(-\sum_{r\in\mathcal T_a}1/r)\ll f(X)$. Under the
normalized weights each prime enters the product $d$ with
probability $1/r$. With $l=\lfloor X^{1/10}\rfloor$, the mean
of $\log d$ is at most $2\log l$ for large $X$ by partial
summation using Farrell \cite[Theorem~3.4]{after}. Markov's
inequality leaves at least $3/5$ of the weight at $d\le l^5$.
The sieve numerator is $O(X+q_0^2)=O(X)$. This gives
$O(Xf(X))$ integers in the block avoiding $\mathcal T_a$.

If $m$ has a divisor in the chosen set and no passing one,
charge it to a failing pair $(m,r)$. The cofactor failure
bound of Farrell \cite[Sections~5 and~9.1]{prime}
on the extended grid is $O((X/R)/\mathcal L^4)$ per scale
for cofactors in the required interval. Before requiring
$2^jm+1$ to be prime the charge is at most
\[
 \sum_R\sum_{\substack{R<r\le 2R\\r\in\mathcal T_a}}
             O(X/(R\mathcal L^4))\ll X/\mathcal L^3,
\]
by the harmonic sum over all integers up to $X$. There are
only 32 odd residues $a$. Summing over them gives the claimed
block bounds for misses of the signed test, hence upper
bounds for the exceptional matrix counts.

Sum the integer bounds over dyadic blocks with $m>\sqrt x$
and add the smaller integers. For the prime count use the
cutoffs of Farrell \cite[Section~9.3]{prime}. Primes with
$2^j>(\log x)^2$ are one modulo the least power of two above
$(\log x)^2$, costing $O(x/\log^2 x)$ even among integers.
Among the other levels, $m\le\sqrt x$ costs
$O(\sqrt x\log\log x)$. On the remaining blocks
$\log X\asymp\log x$ and $2^j\le\mathcal L^3$ for large $x$.
Their block lengths sum to $O(\sum_{j\ge1}x/2^j)=O(x)$.
The discarded terms fit the claimed bounds. The transfers in
Section~\ref{sec:transfer} then give Theorem~\ref{thm:rate},
and $f(x)\to0$ gives Theorem~\ref{thm:orders}.

\section{A density proof from Young's divisor estimate}\label{sec:young}

\subsection*{Young's divisor estimate}

For every natural $X$ take a packet order $B(X)=2^{k(X)+1}$
with $k(X)\ge2$ and $\code{Packets}(4X,k(X))$. A schedule
is admissible if $\log B(X)=O(11^{\log^* X})$, with the binary
iteration stopping at at most two as in Young
\cite[Section~2.1]{young}. Use the original grid of
Section~\ref{sec:count}, with $M$ from this schedule and the
divisor set of primes in its scales congruent to $1\bmod M$.
Let $\mu(X)$ be the sum of their reciprocals. A success for $m$
means a divisor $r$ in this set passing \eqref{eq:test} at
$n=m/r$.

The Lean premise \code{YoungDivisorEstimate} says that for every
admissible schedule there are a real sequence $\epsilon(X)\to0$
and a constant $C>0$ such that for all sufficiently large
natural $X$ we have $\mu(X)=(\log\log X)^{1-\epsilon(X)}$ and
at most $CX/\mu(X)$ odd $m$ in the closed interval $[X,2X]$
with no success. The constant, sequence and thresholds can
depend on the schedule.

Here is why Young's published estimate supplies this premise.
Young \cite[Section~11]{young} derives
$\mu(X)=(\tfrac1{10}\log\log X+O(1))/\varphi(M)$.
The growth bound on an admissible schedule gives
$M=(\log\log X)^{o(1)}$ by the argument of
\cite[Section~2.1]{young}. Thus the displayed formula implies
the required exponent form. The sharper formula is used here
on paper. The formal implication uses only the exponent form
and the failure bound stated at the start of
\cite[Section~9]{young} and proved in Section~11.

Young's count in \cite[Sections~8 to~11]{young} extends to
these schedules because it uses only the common dyadic modulus
at each $X$ and its growth bound. In Lemma~9.1, $e>Y>H_R$ is
coprime to $H_R M$, and the error $O(Y^8H_R M/(X/R))$ tends to
zero. In Lemma~9.2 the shifts have dyadic step $M$ and the
diagonal cost $O(M\mathcal L^2/H_R)$ is negligible. Sections~10.1
and~10.2 use $M\le\mathcal L$ eventually and the reduced class
$2d-1\bmod M$, fixed across divisors because $r\equiv1\pmod M$.
Losses that are powers of $\mathcal L$ are absorbed by the
savings there. Section~11 uses this same modulus in both divisor
moments. Once the common modulus is dyadic, these bounds
use only its stated growth condition.

\subsection*{The congruence and the density}

Fix a natural $A\ge1$. Enlarge the packet order to a fixed
minimum so that $2^{A+3}\mid M$, possible since $M=2^{7+72B}$.
Direct sums permit this enlargement and preserve admissibility
\cite[Section~2.1]{young}. If a divisor passes, then
$n\equiv m\pmod M$ and the gap satisfies $u+1\equiv1-m\pmod M$.
For $m\in\mathcal A$ with $v_2(m-1)<A$, this determines both
the gap's valuation and its odd part modulo eight. The
three-square criterion \cite[\code{ThreeSquares.sum_three_sq_iff}]{three}
would exclude the gap exactly when $m-1=4^h(8t+1)$.
Thus the gap is a sum of three squares.

On the original grid the size estimates of Section~\ref{sec:count}
apply. In this test $r\equiv1\pmod M$ supplies $H(4r)$ directly.
Young \cite[Section~2.2 and Lemma~3.1(i)]{young} uses $g\mid r-1$
to obtain a skew conference of order $r-1$. Adding the
identity gives $H(r-1)$ and the prime transfer of Young
\cite[Lemma~3.3]{youngdensity} gives $H(4r)$.
An alternative, used in Lean, is to use $B\mid r-1$.
The packet of length $(r-1)/B$ and its Walsh fill give $H(r-1)$
by Young \cite[Sections~2 and~2.1]{young}, and the same prime
transfer gives $H(4r)$. Hence Proposition~\ref{prop:cells} and
Lemma~\ref{lem:orient} yield both desired matrices.

For fixed $A$ the analytic exceptions sum to $o(x)$ over
dyadic blocks, because $\mu(X)\to\infty$. The discarded
valuations require $m\equiv1\pmod{2^A}$ and cost at most
$x/2^A+1$. Take the upper limit after division by $x$ and
then let $A$ grow. This proves Theorem~\ref{thm:young}.
For Proposition~\ref{prop:density}, the excluded classes
$1+4^h\bmod 8\cdot4^h$ are disjoint because they have different
valuations of $m-1$. Their relative densities among odds
sum to $\sum_{h\ge1}2/(8\cdot4^h)=1/12$. The classes with
$h>H_0$ lie in $1\bmod 4^{H_0+1}$, so their upper relative
density tends to zero as $H_0$ grows. Omitting $m=1$ does not
change the limit.

\section{Ordinary filling at four times an odd integer}\label{sec:wall}

Let $N=4m$ with $m$ odd. The minus-sign matrix of a doubly
normalized real Hadamard matrix of order $N$ has binary rank
$N-2$. This is the rank of the complementary Hadamard design
by the rank dichotomy of Assmus and Key \cite[Section~2]{assmus},
with the incidence convention of Lander
\cite[Sections~1.1 and~1.2]{lander}. Orrick
\cite[Theorem~4.3(1)]{orrick} records dimension $N-1$ for the
code that records plus signs as ones. Adding the first row
to every other row gives the minus-sign rows, which all have
first coordinate zero. The all-ones first row therefore adds
one dimension to their span. Farrell \cite[Section~1]{paired}
gives the column product form. A nonempty proper even set of
columns cannot have constant entrywise product. To see this, normalize the first row and
column to signs $+1$ and let $B_0=(J-H)/2$, where $J$ is
all ones. Each nonfirst column has $2m$ ones and two such
columns meet in $m$ ones. Over $\mathbb F_2$ we have
\[
 B_0^{\mathsf T}B_0=0\oplus(I_{N-1}+J_{N-1}),\qquad
 \ker B_0=\langle e_1,\mathbf 1\rangle .
\]
The first identity gives rank at least $N-2$. The displayed
generators are in the kernel by normalization and row balance,
giving equality. The indicator of an even set with constant
product lies in this kernel, whose only even vectors are
$0,\mathbf 1$.

For a nontrivial ordinary fill of $R(t,b)$ at order $tb=N$,
with $t,b>1$, the width must be two. If $4\mid b$, each row
of the filling Hadamard matrix has the same row product since
the distance between any two of its rows is the even number
$b/2$. The signs multiplying those rows do not affect the
product. The columns of a filled class would then violate
the column product restriction. At order $b>2$ a real
Hadamard matrix requires $4\mid b$, as can be seen by
normalizing one of three rows and counting the four sign pairs
in the other two. At $b=2$ the width assertion $R(2m,2)$ is
equivalent to $H(4m)$. Filling gives one direction. For the
other, apply $F_2/2$ to consecutive column pairs of a Hadamard
matrix, leaving one sign in each pair and halving the Gram.
This restriction concerns ordinary fills and the argument
here is on paper.

Young's ordinary fill has width $4r$ and order $8nr$
\cite[Sections~2 and~8]{young}. The signed version represents
its rotation cells by complex entries, giving a matrix of half
the order, $Q(4nr)$. Thus the signed fill supplies witnesses
at $4m$ by encoding two real coordinates in each complex
coordinate. The ordinary real fill at $4m$ still faces the
equivalent width-two problem.

At prime targets we combine the signed Young construction
at the odd part of $P-1$ with a conference transfer at
$P$. When $j\ge2$ this supplies the predecessor $Q(P-1)$
and gives $H(8P)$. When $j\ge3$ the halved quaternary input
gives $H(4P)$. The primes give a density zero set of orders
among odd targets, by the prime number theorem. There is no
evident continuation of this argument to almost all odd targets.

A transfer requiring a real conference matrix of order $m+1$
at a general odd target $m$ has its own restriction. For $m>1$,
the conference matrix can be made symmetric for $m\equiv1\pmod4$
and skew-symmetric for $m\equiv3\pmod4$
\cite[Corollary~2.2]{dgs}. In the first case Belevitch's condition
requires $m$ to be a sum of two squares
\cite[Condition~2.5]{vanlint}. Such integers have density zero
by Landau's theorem \cite[Section~1, equation~(1.2)]{berndt}.
For example, Turyn's $Q(22)$ and $Q(34)$, recorded by
Wallis \cite[p.~259]{wallis}, exist although symmetric
conference matrices of those orders are impossible. In the second case a skew
conference matrix $C$ gives the skew Hadamard matrix $I+C$
of order $m+1$. Requiring it at almost all such $m$ would
already require skew Hadamard matrices at almost all orders
$4t$ with $t$ odd, by taking $m=4t-1$.

Turyn's expansion \cite[Theorem~1]{wallis} gives $H(4m)$ from
$Q(2m)$. Compressing real rotation cells, as in this paper, would
require such cells at real order $4m$. An ordinary real fill
at that order would already require the labelled matrix
equivalent to $H(4m)$.

At order $2m$ with $m$ odd, a direct ordinary fill over the
fourth roots must have one class or width one. For the
argument on paper, write $2m=tb$ and let the labelled
weighing matrix $W$ have entries zero or fourth
roots, one nonzero per class in each row, and $WW^*=tI$.
Consider a filling block with $b>1$. Reduction of the inner
product of two of its rows in
$\mathbb Z[i]/(1+i)\cong\mathbb F_2$ sends each fourth root to
one, so orthogonality requires $b$ even. Then $t$ is odd.
The reduction of $W$ is invertible by $WW^*=tI$ and sends
each class indicator to the all-ones vector. This forces $t=1$.
With one class the filling block must have order $2m$. With
width one the weighing matrix itself is already a quaternary
Hadamard matrix of order $2m$.

This leaves open whether constructions with other arrangements
of blocks can give $Q(2m)$ for almost all odd $m$.
Proposition~\ref{prop:half} reaches $Q(2P)$ at primes
$P\equiv1\pmod4$ when $Q((P-1)/2)$ exists, using a
conference matrix.

A continuation would need a second component available at
almost all orders that can combine with a multiple of eight
matrix without losing the factor of two needed at $4m$.
The results here supply structured matrices for almost all odd
parts. Young's divisor estimate supplies them for almost all
$m\in\mathcal A$ without using Dirichlet GRH. Those matrices can serve as
one component if a second construction can use their rotation
cells.

\appendix
\section{Lean statements and audits}\label{sec:lean}

The \href{\proofroot}{Lean repository} contains the proofs at
the following revisions of \code{paf0186/math} and Mathlib,
respectively.
\begin{quote}
\code{da4a5a65c2271205ebeb6f59d888e97b6b073339}\\
\code{3b556f815b813d7d43e156c4ffc2c07abb413ce0}.
\end{quote}
Paths below are relative to \code{hadamard/primes-8p}.
The builds use Lean \code{4.38.0-rc2}. The project READMEs
give the import revisions and reproduction commands.
The saved audits allow only \code{propext},
\code{Classical.choice} and \code{Quot.sound}.

The asymptotic and transfer declarations are in
\code{Young.SignedOrders}, with the one qualification given
below. The package audit files are under \code{package/Package/}.
\begin{itemize}
\item Theorem~\ref{thm:orders} is \code{signedOrdersClosed}
  and Theorem~\ref{thm:rate} is \code{signedRateOrdersClosed},
  both in \prooflink{package/Package/Closed.lean}{Closed.lean}.
  \prooflink{package/Package/ClosedAudit.lean}{ClosedAudit.lean}
  checks both declarations and the imported nonvanishing theorem.
\item Theorem~\ref{thm:young} is \code{young_almost_odd_tiled}
  and Proposition~\ref{prop:density} is \code{young_admissible_density}.
  Both are in \prooflink{package/Package/Young.lean}{Young.lean} and
  checked by \prooflink{package/Package/FinalAudit.lean}{FinalAudit.lean}.
\item Theorem~\ref{thm:signed} is \code{signedWidth}.
  Proposition~\ref{prop:cells} is \code{cells} and \code{quaternary}.
  Their namespace is \code{Young.Eight.Rows.Signed} and
  they are in \prooflink{signed-lemma/Signed.lean}{signed-lemma/Signed.lean}.
  All three are checked by
  \prooflink{signed-lemma/Audit.lean}{signed-lemma/Audit.lean}.
  The same audit checks the converse to \code{cellsOfQuaternary}
  in Lemma~\ref{lem:orient}. Its name in the signed namespace is
  \code{Cells.quaternary}.
\item The other implications of Lemma~\ref{lem:orient} are
  \code{cellsOfQuaternary}, \code{tiledOfQuaternary} and
  \code{realOfTiled}, in
  \prooflink{package/Package/Transfers/Cells.lean}{Transfers/Cells.lean},
  checked by \prooflink{package/Package/CellsAudit.lean}{CellsAudit.lean}.
\item Proposition~\ref{prop:scale} is \code{scaleTransfer},
  in \prooflink{package/Package/Transfers/Scale.lean}{Transfers/Scale.lean}.

  Proposition~\ref{prop:half} is \code{determinantTransfer}, in
  \prooflink{package/Package/Transfers/Determinant.lean}{Transfers/Determinant.lean}.
  Both are checked by
  \prooflink{package/Package/FinalAudit.lean}{FinalAudit.lean}.
\end{itemize}

\code{dyadicG} specializes \code{LFunction_ne_zero_of_half_lt_re}
to (G). The supporting proofs are \code{signedOrders} in
\prooflink{package/Package/Orders.lean}{Orders.lean} and
\code{signedRateOrders} in
\prooflink{package/Package/RateOrders.lean}{RateOrders.lean}.
Theorem~\ref{thm:young} takes \code{YoungDivisorEstimate} as
its only premise. The final package audit prints the definitions
it uses. For instance, \code{Tiled v} denotes real order $2v$.
Section~\ref{sec:wall} is on paper.
See \prooflink{package/status.md}{status.md} for the supporting audits.

\end{document}